\documentclass[aps,pra,reprint,nofootinbib,longbibliography]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{21,64,111}
\definecolor{arm}{RGB}{0,104,112}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdfauthor={Alexander Schmidhuber},
  pdftitle={Counterfeiting Quantum Money from Symmetric Group Actions},
  bookmarksnumbered=true]{hyperref}
\usepackage[all]{hypcap}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Orb}{\mathcal{O}}
\newcommand{\La}{\mathcal{L}}
\newcommand{\QFT}{\mathcal{F}}
\newcommand{\pr}{\operatorname{Pr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\rref}{\operatorname{rref}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cprob}{\operatorname{cp}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\gb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{q}}
\newcommand{\qref}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\dref}[2]{\href{https://doi.org/#1}{#2}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}%
  {\z@}%
  {1.15ex \@plus.5ex \@minus.2ex}%
  {-0.85em}%
  {\normalfont\bfseries}}
\makeatother

\begin{document}

\title{Counterfeiting Quantum Money from Symmetric Group Actions}

\author{\normalfont\small communicated by\\[0.25em]\normalsize Alexander Schmidhuber}
\affiliation{Center for Theoretical Physics, Massachusetts Institute of Technology}

\date{\today}

\begin{abstract}
Bostanci, Nehoran, and Zhandry (STOC 2025) proposed a plain-model quantum
lightning and public-key quantum money framework from non-Abelian group
actions, with three symmetric-group instantiations based on graphs,
symmetric matrices, and linear codes. We break all three instantiations in
quantum polynomial time across every level of verification. First, quantum
lightning falls without solving any isomorphism or code-equivalence
problem: measuring maximally entangled pairs over the full ambient set
yields valid same-serial collisions with the honest mint's acceptance
probability up to the ambient free-orbit fraction, reaching probability
$1-o(1)$ in a single trial for their concrete verifier. Second, using an
explicit rigid orbit, we forge a valid banknote for \emph{any prescribed}
admissible serial number without an input note and regardless of the
mint's starting object, even if kept secret---breaking signed public-key
quantum money. Finally, even with an orbit-membership oracle, we
counterfeit prescribed serial numbers for random graphs, random symmetric
matrices, large-field or random linear codes, and generalized
Reed--Solomon matrices, and defeat any inverse-polynomial invariant domain
filter whenever canonical labeling has negligible error (including graphs,
symmetric matrices, and fixed-field codes of superlogarithmic dimension).
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

One of the earliest ideas in quantum information science is Wiesner's
proposal to encode money in uncloneable quantum states~\cite{Wiesner}. In
Wiesner's scheme, a bank prepares single qubits in random bases and records
the classical preparation instructions under a serial number. Anyone who
knows those instructions can both verify and copy the banknote, so every
verification requires contacting the bank.

Allowing anyone to verify a banknote while preserving unforgeability
defines \emph{public-key quantum money}~\cite{Aaronson,AC,Knots,Lutomirski}.
A stronger primitive, \emph{quantum lightning}~\cite{Lutomirski,Lightning},
makes even minting public: anyone can sample a valid banknote with a random
serial number, and security requires that no quantum polynomial-time
algorithm output a serial number together with two (possibly entangled)
registers that both pass verification for that serial number with
nonnegligible probability. Quantum lightning immediately yields public-key
quantum money: the bank runs the public mint and digitally signs the
resulting serial number~\cite{AC,Lightning}, so counterfeiting a signed note
without forging the signature reduces to producing a second valid state for
that same serial number.

Constructing public-key quantum money or quantum lightning in the plain
model without heavy machinery has remained a central open problem. While
Zhandry~\cite[Corollary~6.6]{Lightning} instantiated the hidden-subspace
approach of Aaronson and Christiano~\cite{AC} from quantum-secure
indistinguishability obfuscation and injective one-way functions, concrete
algebraic proposals have proved fragile; for example, Roberts~\cite{Roberts}
broke the computational assumption underlying Zhandry's quadratic-polynomial
quantum lightning proposal~\cite{Lightning}. Group actions offer an
attractive alternative because public verification reduces to applying group
elements in superposition. Zhandry~\cite{Abelian} constructed public-key
quantum money from Abelian group actions in a generic group action model.
Recently, Bostanci, Nehoran, and Zhandry (BNZ)~\cite{BNZ} generalized this
construction to non-Abelian groups, proving a representation-theoretic
duality and a plain-model security reduction for quantum lightning under
preaction assumptions on the group action. To instantiate their framework
without a single transitive orbit, BNZ proposed three concrete
symmetric-group actions in Section~6.4 of~\cite{BNZ}: $S_N$ acting on
labeled simple graphs, $S_N$ acting on symmetric $N\times N$ matrices over a
finite field, and $S_m$ acting on $n$-dimensional linear codes of length $m$
over $\F_q$ by permuting coordinates (motivated by the McEliece
cryptosystem).

In this paper, we give polynomial-time quantum counterfeiting algorithms
that break all three symmetric-group instantiations across every natural
level of verification strength. Our results form a clean three-level
hierarchy:
\begin{enumerate}
\item \emph{Quantum lightning breaks with no classical algorithm at all}
(Theorem~\ref{thm:bell}). Preparing maximally entangled pairs over the full
ambient set and running the public label measurement on one register
produces valid same-serial collisions across all three actions, without
solving any graph-isomorphism or code-equivalence problem.
\item \emph{Prescribed serial numbers and signed money break for every
starting object, secret or public} (Theorem~\ref{thm:main}). Because the
verifier never inspects the mint's starting object $x$, an adversary can
select a single easily invertible free orbit---such as the tree in
Fig.~\ref{fig:tree}---and prepare a valid banknote for any admissible serial
number without an input note, even if the bank keeps $x$ completely secret
(as in McEliece).
\item \emph{Same-orbit verification breaks for random and structured
starting objects} (Theorem~\ref{thm:own}). Even granting the verifier an
oracle testing membership in the mint's orbit $\Orb_x$, we recover
permutations on $x$ itself for random graphs, random symmetric matrices,
large-field systematic codes, generalized Reed--Solomon matrices, and---via
a companion paper~\cite{Companion}---random linear codes over arbitrary
finite fields. The same self-certifying algorithms also defeat any invariant
verifier filter whose measure exceeds the labeling failure rate---in
particular, any inverse-polynomial fraction of random graphs, symmetric
matrices, or codes over superpolynomial fields or with
$\min(n,m-n)=\omega(\log m)$ over fixed fields
(Remark~\ref{rem:filters}).
\end{enumerate}
What survives these attacks is either a bank-chosen worst-case starting
object paired with an efficient orbit-membership test (deciding orbit
membership while search remains hard), or a transitive non-Abelian group
action whose group has negligible commuting probability.

Our results apply specifically to the three concrete symmetric-group actions
in Section~6.4 of~\cite{BNZ}. BNZ's abstract duality theorem and their
separate construction from dual-mode one-way homomorphisms are outside our
scope. In Appendix~\ref{sec:assumptions}, we connect our attacks to BNZ's
intransitive security reduction~\cite[Proposition~6.19]{BNZ} and exhibit
directly which preaction and bad-irrep assumptions fail.

\subsection{Main intuition}\label{sec:idea}

Consider a bank that picks a graph $X$ with trivial automorphism group (a
\emph{rigid} graph), and
suppose that recovering $\pi\in S_N$ from $X$ and $\pi X$ is computationally
intractable. A banknote in the BNZ scheme is a superposition over the orbit
of $X$,
\begin{equation}
 \sum_{\pi\in S_N} a_\pi \ket{\pi X},
 \label{eq:graph}
\end{equation}
where the amplitudes $a_\pi$ are normalized matrix entries of an irreducible
representation $\rho_\lambda$ of $S_N$ and $\lambda$ is the serial number.
The verifier checks membership in the ambient set of graphs and measures
$\lambda$ by applying random permutations in superposition followed by a
quantum Fourier transform over $S_N$.

Replacing $X$ in~\eqref{eq:graph} by any other rigid graph $Y$ does not
change how permutations act on the amplitudes: any $\sigma\in S_N$ maps
$\pi\mapsto\sigma\pi$ identically on both orbits. Consequently, as BNZ note
in Remark~6.5 of~\cite{BNZ}, verification accepts states supported on other
orbits. To exploit this freedom for a \emph{prescribed} serial number
$\lambda$, we choose $Y$ to be the asymmetric tree in Fig.~\ref{fig:tree},
prepare $\sum_\pi a_\pi\ket{\pi}$ using an inverse quantum Fourier transform
over $S_N$~\cite{Beals,MRR,RRZ}, and perform
\begin{align}
 \sum_\pi a_\pi\ket{\pi}\ket{0}
 &\longmapsto \sum_\pi a_\pi\ket{\pi}\ket{\pi Y}\nonumber\\
 &\longmapsto \ket{0}\sum_\pi a_\pi\ket{\pi Y}.
 \label{eq:erase}
\end{align}
The second step uncomputes $\pi$ by solving graph isomorphism, but only on
a tree chosen by the adversary. Farhi et al.~\cite[Section~3.4]{Knots}
already noted that easy isomorphism on typical graphs obstructs graph-based
quantum money; here, a single easy orbit breaks verification even when the
bank's own graph $X$ is worst-case or secret. By contrast, sampling a
prescribed label $\lambda$ by repeating the honest mint requires
$\exp(\Omega(\sqrt{N}))$ trials in expectation, since the largest Plancherel
probability in $S_N$ is $\exp(-\Theta(\sqrt{N}))$~\cite{VK}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.58cm,y=.57cm, every node/.style={font=\small},
 vertex/.style={circle,draw=inkblue!85,line width=.6pt,fill=white,inner sep=0pt,minimum size=4.4mm},
 root/.style={vertex,fill=inkblue,text=white},ln/.style={line width=.85pt,draw=inkblue!90}]
\begin{scope}
\draw[ln] (0,1.3)--(0,0)--(-1,-.7)--(-2,-1.4);
\draw[ln] (0,0)--(1,-.7)--(2,-1.4)--(3,-2.1);
\node[root] at (0,0){1};
\foreach \x/\y/\n in {0/1.3/2,-1/-.7/3,-2/-1.4/4,1/-.7/5,2/-1.4/6,3/-2.1/7}
  \node[vertex] at (\x,\y){\n};
\node at (.5,-3.0){$Y$};
\end{scope}
\draw[->,thick,arm] (3.2,-.36) -- node[above] {$\pi$} (5.05,-.36);
\begin{scope}[shift={(8.3,0)}]
\draw[ln] (-1.25,0)--(0,0)--(1,.75)--(2,1.5);
\draw[ln] (0,0)--(.75,-.94)--(1.5,-1.88)--(2.75,-1.88);
\node[root] at (0,0){5};
\foreach \x/\y/\n in {-1.25/0/7,1/.75/4,2/1.5/1,.75/-.94/3,1.5/-1.88/6,2.75/-1.88/2}
  \node[vertex] at (\x,\y){\n};
\node at (.7,-3.0){$\pi Y$};
\end{scope}
\end{tikzpicture}
\caption{Recovering a permutation from its action on a rigid tree. The
unique degree-three vertex fixes $\pi(1)=5$, and the three paths of distinct
lengths $1,2,N-4$ determine every other vertex image by its path and
distance from the branch point. Extending the longest path gives a rigid
tree for every $N\geq 7$.}
\label{fig:tree}
\end{figure}

\subsection{Main results}\label{sec:results}

We analyze the verifier of Sections~6.1--6.4 of the full version of
BNZ~\cite{BNZ}. It checks membership in the ambient set $\mathcal X$,
measures the irreducible representation label $\lambda$, and accepts labels
in an efficiently decidable \emph{admissible} subset
$\La\subseteq\widehat G$ of Plancherel mass
$\alpha=\sum_{\lambda\in\La}p_\lambda$. As usual, a function is negligible
if it decays faster than every inverse polynomial in the size parameter.

\begin{theorem}[Quantum lightning collisions without orbit inversion]\label{thm:bell}
Suppose the public admissibility test for $\La$ is efficient. For each of
the three BNZ actions below, there is a quantum algorithm---using no
classical isomorphism or code-equivalence routine and independent of the
mint's starting object $x$, which may be secret---that runs in time
polynomial in the permutation degree, $\log q$ when applicable, and
$\log(1/\eps)$, and outputs a serial number and two registers accepted by
the ideal verifier with probability at least $f\alpha-\eps$:
\begin{enumerate}
\item $S_N$ acting on labeled simple graphs on $N$ vertices, with free-orbit
fraction $f=1-\exp(-\Omega(\sqrt{N}))$.
\item $S_N$ acting on symmetric $N\times N$ matrices over $\F_q$, with
$f=1-\exp(-\Omega(\sqrt{N}))$.
\item $S_m$ acting on $n$-dimensional linear codes of length $m$ over $\F_q$
($0<n<m$, $k=\min(n,m-n)$), where the free-orbit fraction satisfies
\begin{equation}\label{eq:code-free}
 f\geq 1-\frac{1}{q-1}-\frac{2k}{q}\left(1+\binom m2\right)
\end{equation}
for all parameters (in particular $f=1-o(1)$ whenever $q/(km^2)\to\infty$),
and $f=1-o(1)$ both for every fixed field $\F_q$ when
$k\geq(2+\delta)\log_q m$ for any fixed $\delta>0$~\cite{LWZ} and for
arbitrary varying fields when $k=\omega(\log m)$~\cite[Theorem~1]{Companion}.
\end{enumerate}
Moreover, whenever $f\alpha$ has a known inverse-polynomial lower bound
$f_0\alpha_0$, repeating until an admissible label is measured yields an
accepted collision with probability at least $1-\eps$ in time polynomial in
the degree, $\log q$, $1/(f_0\alpha_0)$, and $\log(1/\eps)$.
\end{theorem}

In BNZ's concrete scheme~\cite[Section~6.2, Lemma~6.6, and
Remark~6.13]{BNZ}, admissibility simply excludes one-dimensional
representations, $\La=\{\lambda:d_\lambda\geq 2\}$. Because $S_N$
($N\geq 3$) has only two one-dimensional characters (trivial and sign), each
of Plancherel weight $1/N!$, its admissible mass is $\alpha=1-2/N!$ (and
$1-2/m!$ for codes), so a \emph{single} unboosted trial of
Theorem~\ref{thm:bell} already succeeds with probability
$f(1-2/N!)-\eps=1-o(1)$.

To counterfeit signed public-key quantum money, an adversary must prepare a
second valid banknote for an externally specified serial number.

\begin{theorem}[Prescribed serial numbers]\label{thm:main}
For each of the following actions, there is a quantum algorithm that, given
the public parameters and any admissible serial number, prepares a state
accepted with probability at least $1-\eps$ by the ideal verifier:
\begin{enumerate}
\item $S_N$ acting on labeled simple graphs by permuting the $N$ vertices,
for $N\geq 7$.
\item $S_N$ acting on symmetric $N\times N$ matrices over any finite field
by simultaneously permuting rows and columns, for $N\geq 7$.
\item $S_m$ acting on $n$-dimensional linear codes of length $m$ over $\F_q$
by permuting coordinates, for $k=\min(n,m-n)\geq 16$ and $m\leq q^k/32$.
\end{enumerate}
The running time is polynomial in the permutation degree, $\log q$ when
applicable, and $\log(1/\eps)$. The algorithm uses no input banknote and is
independent of the starting object chosen by the mint, which may remain
secret.
\end{theorem}

In part~3, the length condition $m\leq q^k/32$ lies within a constant factor
of the elementary freeness limit $m\leq q^k$: a $k$-dimensional generator
matrix with more than $q^k$ columns must repeat two columns, producing a
nontrivial transpositional automorphism (and similarly for the dual code).
In particular, Theorem~\ref{thm:main} covers every fixed code rate strictly
between $0$ and $1$ for sufficiently large $m$, including over $\F_2$.

We next consider a stronger verifier equipped with an oracle testing
membership in the orbit $\Orb_x$ of a public starting object $x$. In the
following theorem, the exceptional probability is over $x$ alone; on every
nonexceptional $x$, the algorithm succeeds for all admissible serial
numbers simultaneously.

\begin{theorem}[Counterfeiting on the bank's own orbit]\label{thm:own}
In each of the following cases, there is a quantum algorithm that prepares a
state supported on $\Orb_x$ for any prescribed admissible serial number---and
reproduces the conditional density matrix $\omega_{\lambda,x}$ of an ideally
minted note to trace distance at most $\eps$---in time polynomial in the
permutation degree, $\log q$ when applicable, and $\log(1/\eps)$:
\begin{enumerate}
\item A uniformly random labeled graph or uniformly random symmetric matrix
over $\F_q$, except with probability $\exp(-\Omega(\sqrt{N}))$.
\item A code generated by $[I_n\mid B]$ with $B$ uniform over
$\F_q^{n\times(m-n)}$, except with probability at most
$\min\bigl\{1,\frac{2k}{q}\bigl(1+\binom m2\bigr)\bigr\}$, where $0<n<m$
and $k=\min(n,m-n)$.
\item A uniformly random $n$-dimensional code or uniform systematic
generator as above with $k=\omega(\log m)$, except with probability $o(1)$
over varying fields and negligible in $m$ for each fixed field---and down to
the optimal rigidity threshold $k\geq(2+\delta)\log_q m$ with failure
$o(1)$ for fixed $q$~\cite[Theorem~1]{Companion}.
\item Any $n\times m$ generalized Reed--Solomon matrix ($0<n<m$) over $\F_q$
under column permutation and row reduction, with distinct evaluation points,
nonzero column multipliers, and trivial permutation automorphism group,
including the extension-field Goppa parity-check display in Section~2.4.2
of~\cite{BNZ} under these conditions.
\end{enumerate}
\end{theorem}

The remainder of this paper is structured as follows. In
Section~\ref{sec:quantum}, we review the Fourier formalism of BNZ, prove the
orbit-preparation lemma, and address circuit precision and average-case
inversion. Section~\ref{sec:bell} proves Theorem~\ref{thm:bell}, including
the Schubert-cell superposition over all $n$-dimensional linear codes.
Section~\ref{sec:orbits} constructs the explicit free orbits proving
Theorem~\ref{thm:main}. Section~\ref{sec:own} proves Theorem~\ref{thm:own}
and explains why noticeable-fraction verifier filters also fail.
Section~\ref{sec:discussion} discusses what survives within the group-action
paradigm, and Appendix~\ref{sec:assumptions} examines BNZ's intransitive
preaction assumptions and Proposition~6.19.

\paragraph{AI disclosure.}
The results presented in this paper arose from a broader research program
aimed at developing efficient quantum algorithms for certain algebraic
problems. They are presented separately because they may be of independent
interest.

The broader program makes extensive use of large language models, including
GPT-6 through GPT-6.3, Gemini 4 Neon and Carbon, Claude Opus 5.5, Opus 5.6,
and Fable 5.2. Large language models contributed to the discovery of the
results, the development of the proofs, the cross-checking of technical
details, and the preparation of the manuscript. The author checked the main
results and arguments and assumes responsibility for the contents of this
paper.

\section{Group-action quantum money and orbit preparation}\label{sec:quantum}

In this section, we fix notation following~\cite{BNZ}, derive the isotypic
projectors and conditional minted states, and establish the reversible
orbit-preparation lemma used throughout the paper.

\subsection{Isotypic components, minting, and verification}

Let $G$ be a finite group acting on a finite set $\mathcal X$, with orbits
$\Orb_x=\{gx:g\in G\}$. An orbit is \emph{free} if $gx=x$ implies $g=1$.
The action defines the unitary representation $R(g)\ket{z}=\ket{gz}$ on
$\C[\mathcal X]$. We assume unique classical encodings of elements of
$\mathcal X$ and efficient reversible implementations of the group
operations and the action (realizing $\ket{g}\ket{z}\mapsto\ket{g}\ket{gz}$
cleanly by computing $z'=gz$ and uncomputing $z=g^{-1}z'$). For finite fields $\F_q$, we use a standard
encoding identifying field elements with $\{0,\dots,q-1\}$ (with $0,1$
encoding the additive and multiplicative identities) and field arithmetic in
time $\poly(\log q)$. Running times are measured in the full parameter size
(permutation degree and $\log q$ where applicable), since a short serial
number such as $(N-1,1)$ specifies an $O(N^2)$-qubit register.

Let $\{\rho_\lambda:\lambda\in\widehat G\}$ be a complete set of
inequivalent unitary irreducible representations of $G$, with dimensions
$d_\lambda$ and characters $\chi_\lambda(g)=\tr\rho_\lambda(g)$. The
orthogonal projector onto the $\lambda$-\emph{isotypic component} of
$\C[\mathcal X]$ is
\begin{equation}
 P_\lambda=\frac{d_\lambda}{|G|}
 \sum_{g\in G}\chi_\lambda(g^{-1})R(g).
 \label{eq:projector}
\end{equation}
Note that $P_\lambda$ is block diagonal across orbits; we write
$P_{\lambda,x}$ for its restriction to $\C[\Orb_x]$. The quantum Fourier
transform $\QFT_G$ is specified by its inverse on basis states
($1\leq i,j\leq d_\lambda$),
\begin{equation}
 \QFT_G^\dagger\ket{\lambda,i,j}
 =\sqrt{\frac{d_\lambda}{|G|}}
 \sum_{g\in G}\rho_\lambda(g^{-1})_{ij}\ket{g}.
 \label{eq:fourier}
\end{equation}
Unitarity of $\QFT_G$ and Eq.~\eqref{eq:projector} follow directly from
Schur orthogonality,
\begin{equation}
 \frac{1}{|G|}\sum_{g\in G}
 \overline{\rho_\lambda(g)_{ij}}\,\rho_\mu(g)_{ab}
 =\frac{\delta_{\lambda\mu}\delta_{ia}\delta_{jb}}{d_\lambda}.
 \label{eq:schur}
\end{equation}

\paragraph{Minting.}
Starting from a public (or secret) point $x$ on a free orbit, the mint
prepares a uniform superposition over $G$, applies the action to $x$, and
inverts the group register to obtain
\begin{equation}
 \frac{1}{\sqrt{|G|}}\sum_{g\in G}\ket{g^{-1}}\ket{gx}.
 \label{eq:mint}
\end{equation}
Applying $\QFT_G$ to the first register and measuring $(\lambda,j,i)$ leaves
the second register in the state
\begin{equation}
 \ket{\psi^{\lambda,x}_{ij}}=
 \sqrt{\frac{d_\lambda}{|G|}}\sum_{g\in G}
 \rho_\lambda(g^{-1})_{ij}\ket{gx},
 \label{eq:note}
\end{equation}
and publishes only $\lambda$ as the serial number. Because the basis states
$\ket{gx}$ are orthonormal on a free orbit, each triple $(\lambda,j,i)$
occurs with probability $1/|G|$, so $\lambda$ follows the Plancherel
distribution $p_\lambda=d_\lambda^2/|G|$. For an admissible set
$\La\subseteq\widehat G$ with known inverse-polynomial lower bound
$\alpha_0\leq\alpha=\sum_{\lambda\in\La}p_\lambda$, the mint repeats until
$\lambda\in\La$ (stopping after $\lceil\ln(1/\delta)/\alpha_0\rceil$
trials). For $S_N$, $\max_\lambda p_\lambda=\exp(-\Theta(\sqrt{N}))$~\cite{VK},
so obtaining any prescribed label by repeated minting requires
$\exp(\Omega(\sqrt{N}))$ expected trials.

\paragraph{Verification.}
The verifier checks support on $\mathcal X$, executes~\eqref{eq:mint} with
the candidate note in place of $\ket{x}$, and checks whether the measured
label agrees with the claimed admissible $\lambda$. The Kraus operator for
outcome $(\lambda,j,i)$ is
$K_{ji}=\frac{\sqrt{d_\lambda}}{|G|}\sum_g\rho_\lambda(g^{-1})_{ij}R(g)$.
Summing over $i,j$ and substituting $h=gs$ yields
\begin{equation}
 \sum_{i,j} K_{ji}^\dagger K_{ji}
 =\frac{d_\lambda}{|G|^2}\sum_{g,h}\chi_\lambda(gh^{-1})R(g^{-1}h)
 =P_\lambda,
 \label{eq:verify}
\end{equation}
which holds even on nonfree orbits. To preserve an accepted note, the
verifier coherently computes the Fourier outcome, copies \emph{only} the
label $\lambda$ into an output register, and uncomputes the remaining
registers before reading the copy. On a free orbit, substituting
$g\mapsto h^{-1}g$ in~\eqref{eq:note} gives
\begin{equation}
 R(h)\ket{\psi^{\lambda,x}_{ij}}=
 \sum_{\ell=1}^{d_\lambda}\rho_\lambda(h)_{\ell j}
 \ket{\psi^{\lambda,x}_{i\ell}}.
 \label{eq:action}
\end{equation}
Hence the $j$ index carries a copy of $\rho_\lambda$ while $i$ distinguishes
the $d_\lambda$ copies. The $d_\lambda^2$ states~\eqref{eq:note} form an
orthonormal basis of $\im P_{\lambda,x}$, so a recipient's state conditioned
on $\lambda$ is the maximally mixed isotypic state
\begin{equation}
 \omega_{\lambda,x}=\frac{P_{\lambda,x}}{d_\lambda^2}.
 \label{eq:mixed}
\end{equation}

\subsection{Preparing a state from an invertible orbit}\label{sec:prep}

Inverting the orbit map on a chosen point reverses the order in which the
serial number and quantum state are generated, removing any dependence on
$p_\lambda$.

\begin{lemma}\label{lem:orbit}
Suppose one can efficiently construct a point $y\in\mathcal X$ and evaluate
a deterministic polynomial-time classical function $D_y$ such that
\begin{equation}
 D_y(gy)=g\qquad\text{for all }g\in G.
 \label{eq:inverse}
\end{equation}
Then one inverse Fourier transform $\QFT_G^\dagger$ and polynomially many
reversible classical gates suffice to prepare $\ket{\psi^{\lambda,y}_{ij}}$
for any valid Fourier basis index $(\lambda,i,j)$.
\end{lemma}

\begin{proof}
Prepare $\QFT_G^\dagger\ket{\lambda,i,j}$ via~\eqref{eq:fourier} and append
a zero-initialized register. Coherently compute $gy$ into this register and
clear the forward computation's workspace while $g$ is still available. Then
apply the clean reversible map
$\ket{w}\ket{z}\mapsto\ket{w\oplus D_y(z)}\ket{z}$ with $w=g$ and $z=gy$,
using binary encodings of group elements. Off $\Orb_y$ the classical circuit
may output any fixed-length string; on $\Orb_y$ it resets the first register
to $\ket{0}$ and implements the isometry $V_y\ket{g}=\ket{gy}$, producing
$\ket{\psi^{\lambda,y}_{ij}}$. Condition~\eqref{eq:inverse} implies
freeness, so~\eqref{eq:action} guarantees ideal acceptance.
\end{proof}

For $G=S_N$, irreducible labels are partitions of $N$, and the indices $i,j$
correspond to standard Young tableaux of shape $\lambda$ in Beals's
transform~\cite{Beals}. Filling the Young diagram row by row supplies valid
indices $(i,j)$ in polynomial time even when $d_\lambda$ is exponentially
large. To reproduce the conditional mixed state $\omega_{\lambda,y}$
in~\eqref{eq:mixed}, we sample $i$ and $j$ independently and uniformly: by
the hook-length formula~\cite{Hook}, the number of standard Young tableaux
of shape $\lambda$ is $N!/\prod_{u\in\lambda}h(u)$ (an integer of
$O(N\log N)$ bits), so placing $N$ in a removable corner with probability
proportional to the count for the remaining shape and recursing samples a
uniform tableau in polynomial time.

\paragraph{Precision and approximate verifiers.}
Over $S_N$, $\QFT_{S_N}$ can be implemented to operator-norm error $\eta$ in
time polynomial in $N$ and $\log(1/\eta)$~\cite{Beals,MRR}, and specifically
in $O(N^{5/2}\poly\log(N/\eta))$ gates~\cite[Theorem~1.1]{RRZ}.
Reversible classical steps are exact. Replacing $s$ ideal unitaries by
approximations of operator-norm error at most $\eta$ shifts the output by at
most $s\eta$ in trace distance $\frac12\|\rho-\sigma\|_1$ by telescoping and
contractivity, and bounded integer sampling can be truncated with
exponentially small error. Setting the total error budget to $\eps$ yields
acceptance probability at least $1-\eps$ against the ideal verifier (and at
least $1-\eps-\delta_V$ against a fixed verifier whose acceptance effect
satisfies $\|\widetilde P_\lambda-P_\lambda\|_\infty\leq\delta_V$). If one
further wishes to match the conditional output of a finite-precision mint on
a rare label $\lambda$, conditioning a joint state of trace-distance error
$\Delta<p_\lambda$ increases the error to at most $2\Delta/p_\lambda$; since
$p_\lambda\geq 1/|G|$, setting $\Delta\leq\eps/(2|G|)$ adds only
$O(\log|G|)$ bits of precision.

\paragraph{Average-case inversion.}
Even a randomized classical algorithm that inverts a uniformly random
translate of a fixed free $y$ with known inverse-polynomial probability at
least $p$ suffices. Given $z=gy$, draw a uniform $a\in G$, attempt to invert
$az$, left-multiply the candidate by $a^{-1}$, and check the result. Drawing
$r\geq p^{-1}\ln(|G|/\eps)$ independent multipliers and random tapes before
state preparation ensures by a union bound that the same fixed list succeeds
simultaneously on \emph{every} $g\in G$ with probability at least $1-\eps$.
Returning the first verified answer then yields a deterministic $D_y$ for
Lemma~\ref{lem:orbit}.

\section{Lightning collisions without orbit inversion}\label{sec:bell}

In quantum lightning, the two forged registers may be entangled and their
common serial number need not be fixed in advance. As observed by Kane, Sharif, and Silverberg~\cite[Remark~3.2]{KSS} (in the
setting of Kane's Bell-state minting protocol~\cite[Section~2]{Kane}), a
maximally entangled state is invariant under real orthogonal basis changes. Applied to real isotypic projectors,
this yields same-serial collisions across all three BNZ actions without any
classical inversion algorithm.

\begin{proposition}\label{prop:bell}
Suppose the public coarse label measurement and admissibility test are
efficient. Let $\mathcal Y\subseteq\mathcal X$ be a nonempty $G$-invariant
subset for which the pure uniform superposition
$\ket{\mathcal Y}=|\mathcal Y|^{-1/2}\sum_{z\in\mathcal Y}\ket{z}$ can be
prepared with all work registers cleared. If every admissible character
$\chi_\lambda$ ($\lambda\in\La$) is real valued, then a single-trial
quantum procedure outputs a serial number and two registers accepted by the
ideal verifier with probability at least
\begin{equation}
 p_{\mathrm{adm}}-\eta,
 \qquad
 p_{\mathrm{adm}}=\frac{1}{|\mathcal Y|}\sum_{\lambda\in\La}
 \rank\big(P_\lambda|_{\C[\mathcal Y]}\big),
 \label{eq:bellprob}
\end{equation}
where $\eta$ is the combined trace-distance error of preparing
$\ket{\mathcal Y}$ and running the coherent coarse label measurement. If a
fraction $f$ of $\mathcal Y$ lies on free orbits, then
$p_{\mathrm{adm}}\geq f\alpha$. Moreover, if $f_0\alpha_0\leq f\alpha$ is a
known inverse-polynomial lower bound, repeating up to
$\lceil 2\ln(2/\eps)/(f_0\alpha_0)\rceil$ trials with
$\eta\leq\eps f_0\alpha_0/4$ produces an accepted collision with probability
at least $1-\eps$.
\end{proposition}

\begin{proof}
Copy the computational basis label of $\ket{\mathcal Y}$ into a second
register via bitwise CNOT gates to prepare
\begin{equation}
 \ket{\Phi_{\mathcal Y}}
 =\frac{1}{\sqrt{|\mathcal Y|}}\sum_{z\in\mathcal Y}\ket{z}\ket{z}.
 \label{eq:bellstate}
\end{equation}
For any operator $A$ on $\C[\mathcal Y]$,
$(A\otimes I)\ket{\Phi_{\mathcal Y}}
=(I\otimes A^{\mathsf T})\ket{\Phi_{\mathcal Y}}$. For each $\lambda\in\La$,
reality of $\chi_\lambda$ gives
$\chi_\lambda(g^{-1})=\overline{\chi_\lambda(g)}=\chi_\lambda(g)\in\R$.
Since $R(g)^{\mathsf T}=R(g^{-1})$ on $\C[\mathcal Y]$,
Eq.~\eqref{eq:projector} implies that $P_\lambda|_{\C[\mathcal Y]}$ is real
symmetric. Applying the coherent, label-preserving coarse measurement to the
first register therefore returns $\lambda$ with probability
$\bra{\Phi_{\mathcal Y}}(P_\lambda\otimes I)\ket{\Phi_{\mathcal Y}}
=|\mathcal Y|^{-1}\rank(P_\lambda|_{\C[\mathcal Y]})$ and projects the pair
onto the state proportional to
$(P_\lambda\otimes I)\ket{\Phi_{\mathcal Y}}
=(P_\lambda\otimes P_\lambda)\ket{\Phi_{\mathcal Y}}$, which passes ideal
verification on both registers with certainty. Summing over $\lambda\in\La$
and subtracting the circuit error $\eta$ proves~\eqref{eq:bellprob}. Each
free orbit in $\mathcal Y$ has size $|G|$ and contributes $d_\lambda^2$ to
$\rank P_\lambda$, yielding
$p_{\mathrm{adm}}\geq f\sum_{\lambda\in\La}d_\lambda^2/|G|=f\alpha$.

For the boosted bound (assuming $\eps\leq 1$), each trial outputs an
admissible label with probability
$\widetilde p_{\mathrm{adm}}\geq p_{\mathrm{adm}}-\eta\geq\frac12
f_0\alpha_0$. Hence all $R=\lceil 2\ln(2/\eps)/(f_0\alpha_0)\rceil$ trials
fail to return an admissible label with probability at most
$e^{-Rf_0\alpha_0/2}\leq\eps/2$. Conditioned on the first admissible trial,
the output state lies within trace distance at most
$2\eta/p_{\mathrm{adm}}\leq\eps/2$ of the ideal conditional state (which
passes verification with probability~$1$), giving total failure probability
at most $\eps$.
\end{proof}

Because every permutation in $S_N$ is conjugate to its inverse, all
irreducible characters of $S_N$ are real valued. Moreover, the coherent
coarse label measurement is implementable to trace-distance error $\eta_2$
in time polynomial in the permutation degree, $\log q$ when applicable, and
$\log(1/\eta_2)$ using $\QFT_{S_N}$~\cite{Beals,MRR,RRZ} and exact
reversible implementations of the group action. To prove
Theorem~\ref{thm:bell}, it therefore remains to prepare the pure uniform
superposition $\ket{\mathcal X}$ for each of the three ambient sets and
bound its free-orbit fraction $f$.

\subsection{Uniform superpositions over graphs, matrices, and codes}

\paragraph{Graphs.}
Let $\mathcal Y=\mathcal X$ be the set of all $2^{\binom N2}$ labeled
simple graphs on $N$ vertices. Applying a Hadamard gate to each of the
$\binom N2$ edge qubits prepares $\ket{\mathcal X}$ exactly in depth one, so
$\ket{\Phi_{\mathcal X}}$ is simply a product of $\binom N2$ Bell pairs in
depth two. Section~\ref{sec:random-graphs} shows that a uniformly random
graph is rigid except with probability $\exp(-\Omega(\sqrt{N}))$, giving
$f=1-\exp(-\Omega(\sqrt{N}))$.

\paragraph{Symmetric matrices over $\F_q$.}
Let $\mathcal Y=\mathcal X$ be the set of all $q^{N(N+1)/2}$ symmetric
$N\times N$ matrices over $\F_q$, determined uniquely by their
$\binom{N+1}{2}$ upper-triangular entries (copied reversibly to the lower
triangle). To handle arbitrary $q$, we prepare the uniform superposition
$\ket{u_q}=q^{-1/2}\sum_{a=0}^{q-1}\ket{a}$ on $b=\lceil\log_2 q\rceil$
qubits with no residual ancillas. Write $q-1=\sum_{j=0}^{b-1}t_j 2^j$ in
binary, initialize $\ket{0}^{\otimes b}$, and sweep $j=b-1,\dots,0$ in
descending order:
\begin{itemize}
\item if $(x_{b-1},\dots,x_{j+1})\neq(t_{b-1},\dots,t_{j+1})$, apply a
Hadamard gate to qubit $j$;
\item if $(x_{b-1},\dots,x_{j+1})=(t_{b-1},\dots,t_{j+1})$ and $t_j=0$,
leave qubit $j$ in $\ket{0}$;
\item if $(x_{b-1},\dots,x_{j+1})=(t_{b-1},\dots,t_{j+1})$ and $t_j=1$,
set $r_j=((q-1)\bmod 2^j)+1$ and rotate qubit $j$ from $\ket{0}$ to
$\sqrt{\frac{2^j}{2^j+r_j}}\ket{0}+\sqrt{\frac{r_j}{2^j+r_j}}\ket{1}$.
\end{itemize}
By induction on $j$, after step $j$ every prefix $(x_{b-1},\dots,x_j)$ at
most $(t_{b-1},\dots,t_j)$ carries squared amplitude equal to $q^{-1}$ times
its number of completions in $\{0,\dots,q-1\}$, while larger prefixes have
zero amplitude. After $j=0$ the state is exactly $\ket{u_q}$, using $b$
multi-controlled single-qubit gates (approximated to error $\eta_0$ in
$\poly(\log q,\log(1/\eta_0))$ elementary gates with all work qubits reset
to $\ket{0}$). Preparing $\ket{u_q}$ independently
on every upper-triangular entry and copying symmetrically yields
$\ket{\mathcal X}$, and Section~\ref{sec:random-graphs} gives
$f=1-\exp(-\Omega(\sqrt{N}))$.

\paragraph{Linear codes via Schubert cells.}
Let $\mathcal Y$ be the Grassmannian $\Gr(n,m;\F_q)$ of all $\gb{m}{n}$
subspaces of dimension $n$ in $\F_q^m$, represented uniquely by their
$n\times m$ reduced row echelon (RREF) matrices $R$. Each RREF matrix is uniquely specified by its pivot
indicator string $p=(p_1,\dots,p_m)\in\{0,1\}^m$ of Hamming weight $n$,
together with $r_c=\sum_{j<c}p_j$ free entries from $\F_q$ in rows
$1,\dots,r_c$ of each nonpivot column $c$ ($p_c=0$); each pivot column $c$
($p_c=1$) equals the standard basis vector $e_{r_c+1}$, and all other
entries are zero. The number of free entries for a pivot string $p$ is
$F(p)=\sum_{c:p_c=0}r_c$, with $\sum_{|p|=n}q^{F(p)}=\gb{m}{n}$.

We first prepare $\gb{m}{n}^{-1/2}\sum_{|p|=n}q^{F(p)/2}\ket{p}$ cleanly
using an $m$-qubit pivot register $\ket{p}$ and an $O(\log n)$-qubit counter
$\ket{r}$, both initialized to zero. For $c=1,\dots,m$, put $t=m-c+1$ and
$s=n-r$. Controlled on $\ket{r}$ (for $0\leq s\leq t$, acting trivially
otherwise), rotate qubit $p_c$ from $\ket{0}$ to
\begin{equation}
 \sqrt{\frac{q^{t-s}-1}{q^t-1}}\,\ket{0}
 +\sqrt{\frac{q^{t-s}(q^s-1)}{q^t-1}}\,\ket{1},
 \label{eq:schubert}
\end{equation}
and then increment $\ket{r}\mapsto\ket{r+1}$ controlled on $p_c=1$. To check
the amplitudes, suppose $r$ pivots have been placed in columns
$1,\dots,c-1$. Every completion of $(p_c,\dots,p_m)$ has $t-s$ remaining
nonpivot columns, each receiving $r$ free entries from the $r$ earlier
pivots, so the $q$-weighted sum over completions is
$W(r;t,s)=q^{r(t-s)}\gb{t}{s}$. Setting $p_c=1$ contributes
$W(r+1;t-1,s-1)=q^{r(t-s)}\cdot q^{t-s}\gb{t-1}{s-1}$, whereas $p_c=0$
contributes $q^r W(r;t-1,s)=q^{r(t-s)}\gb{t-1}{s}$. By the Gaussian Pascal
identity $\gb{t}{s}=q^{t-s}\gb{t-1}{s-1}+\gb{t-1}{s}$, the ratios
$W(r+1;t-1,s-1)/W(r;t,s)$ and $q^r W(r;t-1,s)/W(r;t,s)$ simplify directly to
$q^{t-s}(q^s-1)/(q^t-1)$ and $(q^{t-s}-1)/(q^t-1)$, matching
Eq.~\eqref{eq:schubert} (with boundary values $0$ at $s=0$ and $1$ at
$s=t$). After $c=m$, every branch has weight $n$, so $\ket{r}=\ket{n}$
deterministically and resets to $\ket{0}$ by subtracting $n$.

Next, append an $n\times m$ matrix register $\ket{R}$ initialized to zero
and sweep $c=1,\dots,m$ again with $\ket{r}$: controlled on $p_c=1$ and
$\ket{r}$, add $1\in\F_q$ to $R_{r+1,c}$; controlled on $p_c=0$ and
$\ket{r}$, apply the $\ket{u_q}$ preparation unitary to
$R_{1,c},\dots,R_{r,c}$; then increment $\ket{r}$ controlled on $p_c=1$. At
$c=m$ reset $\ket{r}=\ket{n}$ to $\ket{0}$. Finally, uncompute $\ket{p}$
from $\ket{R}$: in an RREF matrix, $p_c=1$ if and only if some row has
column $c$ as its leftmost nonzero entry, so XORing this classical predicate
of $R$ into $p_c$ resets $\ket{p}$ to $\ket{0}^{\otimes m}$. Each code $R$
with pivot string $p$ acquires amplitude
$(q^{F(p)}/\gb{m}{n})^{1/2}\cdot q^{-F(p)/2}=\gb{m}{n}^{-1/2}$, yielding the
exact pure uniform superposition $\ket{\Gr(n,m;\F_q)}$ in
$\poly(m,\log q,\log(1/\eta_1))$ gates.

To bound the free-orbit fraction $f$ of $\Gr(n,m;\F_q)$, note that the
fraction of subspaces whose first $n$ columns form an information set (i.e.,
having a unique systematic generator $[I_n\mid B]$) satisfies
\begin{align}
 \frac{q^{n(m-n)}}{\gb{m}{n}}
 &=\prod_{j=1}^n\frac{1-q^{-j}}{1-q^{-(m-n+j)}} \nonumber\\
 &\geq\prod_{j=1}^n(1-q^{-j})
 \geq 1-\frac{1}{q-1}.
 \label{eq:sysfrac}
\end{align}
Conditioned on this event, $B$ is uniform over $\F_q^{n\times(m-n)}$, and
Section~\ref{sec:large} proves that such a code is rigid except with
probability at most $\frac{2k}{q}\bigl(1+\binom m2\bigr)$. Combining this
with~\eqref{eq:sysfrac} gives Eq.~\eqref{eq:code-free}. For fixed fields
$\F_q$ with $k\geq(2+\delta)\log_q m$, Li, Wang, and Zhou~\cite{LWZ} prove
that a uniformly random $n$-dimensional code is rigid (has trivial monomial,
hence permutation, automorphism group) with probability
$1-o(1)$ (see also~\cite{LPR} for $q=2$); for arbitrary varying fields with
$k=\omega(\log m)$, rigidity with probability $1-o(1)$ follows from
Theorem~1 of our companion paper~\cite{Companion}. Proposition~\ref{prop:bell} now completes
the proof of Theorem~\ref{thm:bell}.

\begin{remark}\label{rem:bell-purity}
Purity of $\ket{\mathcal Y}$ is essential in Proposition~\ref{prop:bell}:
computing $gx$ from a uniform superposition over $G$ and discarding $g$
yields a classical mixture rather than $\ket{\Phi_{\Orb_x}}$. Moreover, the
two states produced by Theorem~\ref{thm:bell} are entangled and share a
random serial number, so Theorem~\ref{thm:bell} alone does not forge a
prescribed signed serial number.
\end{remark}

\section{Prescribed serial numbers via explicit free orbits}\label{sec:orbits}

We now prove Theorem~\ref{thm:main} by constructing, for each of the three
BNZ actions, an explicit point $y\in\mathcal X$ with an efficient
deterministic orbit inverter $D_y$ and invoking Lemma~\ref{lem:orbit}.

\paragraph{Graphs and symmetric matrices.}
For graphs of order $N\geq 7$, let $Y$ be the tree in Fig.~\ref{fig:tree}
having one vertex of degree three and three paths of distinct lengths
$1,2,N-4$. Given adjacency lists for $\pi Y$, locating the unique
degree-three vertex and traversing each path recovers $\pi$ in linear time.
For symmetric $N\times N$ matrices over any finite field $\F_q$, take the
$0$--$1$ adjacency matrix of $Y$; simultaneous row and column permutations
relabel the graph. Lemma~\ref{lem:orbit} proves parts~1 and~2 of
Theorem~\ref{thm:main}.

\subsection{Rate-one-half core for linear codes}\label{sec:core}

An $n$-dimensional linear code $C\subseteq\F_q^m$ is represented by the
unique reduced row echelon form of any generator matrix $M\in\F_q^{n\times m}$.
For a permutation matrix $S_\pi$ (defined by $S_\pi e_j=e_{\pi(j)}$), the
action is
\begin{equation}
 M\longmapsto\rref(M S_\pi^{\mathsf T}).
 \label{eq:codeaction}
\end{equation}
Because row reduction applies an unknown change of basis in $\GL_n(\F_q)$ to
every column, we encode coordinate positions in a property invariant under
row operations: \emph{which triples of columns are linearly dependent}.

Since orthogonal complementation commutes with coordinate permutations and
is efficient in both directions, it suffices to construct a code of
dimension $k=\min(n,m-n)\geq 16$ and length $m\geq 2k$ with
$m\leq q^k/32$. Set $r=k-1\geq 15$ and consider a cycle on vertices
$1,\dots,r$ indexed cyclically. Take the $2k$ columns in $\F_q^k$:
\begin{equation}
 \underbrace{e_1,\dots,e_r}_{\text{vertices}},\qquad
 \underbrace{e_1+e_2,\dots,e_r+e_1}_{\text{edges}},\qquad
 e_k,\quad b,
 \label{eq:cycle}
\end{equation}
where $b\in\F_q^k$ is the $0$--$1$ indicator of five vertices starting at
vertex~$1$ with successive cyclic gaps
\begin{equation}
 1,\quad 2,\quad 3,\quad 4,\quad r-10,
 \label{eq:gaps}
\end{equation}
which are pairwise distinct since $r\geq 15$.

The only linearly dependent triples among~\eqref{eq:cycle} are
$\{e_i,e_{i+1},e_i+e_{i+1}\}$. Indeed, $e_k$ is the sole column outside
$\spn\{e_1,\dots,e_r\}$, and $b$ has Hamming weight five whereas the union
of any two vertex or edge supports has size at most four. No two of the
remaining $2r$ columns are proportional, so in any dependent triple every
coordinate in the union of their supports must appear at least twice. One
edge forces both of its endpoints; two distinct edges leave two exposed
endpoints that a single vertex cannot both cover; and three edges would have
to form a triangle, impossible in a cycle of length $r\geq 15$.

Given $\rref(M S_\pi^{\mathsf T})$ for this $2k$-column core, count the
dependent triples containing each column: vertices appear twice, edges once,
and $e_k,b$ never appear. The triples reconstruct the cycle up to dihedral
symmetry, and membership in the vertex span distinguishes $b$ from $e_k$.
Expressing $b$ in the recovered vertex basis reveals the five marked
vertices, whose consecutive gaps $1,2$ fix the origin and orientation
uniquely, recovering the permutation of all $2k$ columns.

\subsection{Extending to arbitrary length \texorpdfstring{$m\leq q^k/32$}{m <= q\string^k/32}}\label{sec:extend}

\paragraph{Fields with $q>2$.}
Choose one-dimensional subspaces of $\F_q^k$ containing none of the $2k$
columns in~\eqref{eq:cycle}. From each chosen line take between two and
$q-1$ distinct nonzero vectors; if one position remains, fill it with the
zero vector. To invert, remove any zero column and then delete every
proportionality class of nonzero columns of size at least two. The surviving
columns are precisely the core~\eqref{eq:cycle}; recovering its vertex basis
identifies every deleted column by its coordinates in that basis. There are
$q^k-1-2k(q-1)>q^k/32$ available nonzero vectors for $k\geq 16$ and
$q\geq 3$. Enumerating lines via representatives with first nonzero entry
$1$ until $m-2k$ extra columns are obtained takes time $\poly(m,k,\log q)$.

\paragraph{The binary field $q=2$.}
Over $\F_2$, proportional nonzero columns would coincide and introduce
automorphisms. Instead, we append columns participating in no dependent
triples. Properly $3$-color the cycle using the three nonzero vectors
$c_1,\dots,c_r\in\F_2^2$, and set $L(v)=\sum_{i=1}^r v_i c_i$ for
$v\in\F_2^r$. Identifying $\F_2^r$ with the subspace of $\F_2^k$ having last
coordinate zero, select $m-2k$ distinct additional columns satisfying
\begin{equation}
 v_1=1,\qquad L(v)=L(b),\qquad |v|\geq 6,
 \label{eq:extra}
\end{equation}
where $|v|$ is Hamming weight. Since $b$ satisfies the three linear
constraints, they are consistent and admit at least $2^{k-4}$ affine
solutions. At most $\sum_{j=0}^4\binom{k-2}{j}$ solutions have weight at
most five: at $k=16$ this sum is $1471<2048=2^{k-5}$, and increasing $k$ by
one at most doubles the sum by Pascal's identity. Hence at least $2^{k-5}$
eligible columns exist, sufficing for $m\leq 2^k/32$, and enumerating affine
solutions discards only polynomially many low-weight vectors.

Call $b$ and the added columns \emph{heavy}. Any dependent triple over
$\F_2$ sums to zero. One heavy column cannot equal the sum of two light
columns by weight; two heavy columns sum into $\ker L$, which contains no
vertex or edge because adjacent colors differ and are nonzero; three heavy
columns have first coordinate summing to $1$; and $e_k$ remains the unique
column outside the vertex span. Thus the dependent triples are unchanged.
Discarding $e_k$ outside the vertex span and listing the recovered vertex
columns in an arbitrary order preserves Hamming weights in that basis, so
the unique heavy column of weight five identifies $b$. The marked cycle then orders the vertices, and the coordinates of every
remaining column recover its original position in polynomial time.
Lemma~\ref{lem:orbit} completes the proof of Theorem~\ref{thm:main}.

\section{Counterfeiting on the bank's own orbit}\label{sec:own}

The attacks in Theorems~\ref{thm:bell} and~\ref{thm:main} never inspect the
mint's starting object $x$. In this section, we strengthen the verifier with
an oracle checking membership in $\Orb_x$ for a public starting object $x$
and prove Theorem~\ref{thm:own} by inverting permutations on $\Orb_x$
itself. By Lemma~\ref{lem:orbit} and uniform tableau sampling
(Section~\ref{sec:prep}), efficient unique recovery on $\Orb_x$ also
reproduces the conditional minted density matrix $\omega_{\lambda,x}$ to
trace distance $\eps$.

\subsection{Random graphs and symmetric matrices}\label{sec:random-graphs}

Canonical labeling of random graphs goes back to Babai and
Ku\v{c}era~\cite{BK} and Babai, Erd\H{o}s, and Selkow~\cite{BES}. We include
a short self-contained proof for a local degree invariant that also handles
symmetric matrices over small fields.

Let each edge of an $N$-vertex graph be present independently with
probability $p\in[1/3,1/2]$. Assign each vertex its degree together with the
multiset of degrees of its neighbors. Fix two distinct vertices $u,v$ and
expose the induced subgraph $F$ on the remaining $N-2$ vertices. Partition
$V(F)$ into two nearly equal parts and condition on the edges internal to
the first part. The degrees of vertices in the first part are then
independent shifted binomials, each with maximum point probability
$O(N^{-1/2})$ by Stirling's formula. For each degree value, a Chernoff bound
limits its multiplicity in the first part to at most $C\sqrt{N}$ except with
probability $\exp(-\Omega(\sqrt{N}))$ for a sufficiently large constant $C$.
A union bound over the $O(N)$ degrees shows that $F$ exhibits at least
$\Omega(\sqrt{N})$ distinct degrees except with probability
$\exp(-\Omega(\sqrt{N}))$.

Let $A$ be the adjacency matrix. If $u$ and $v$ receive identical labels,
then for every $j$,
\begin{equation}
 \sum_{w:\,\deg_F(w)=j}(A_{uw}-A_{vw})=0.
 \label{eq:neighbors}
\end{equation}
Indeed, common neighbors contribute equally to both multisets, neighbors
exclusive to $u$ or $v$ have final degree $\deg_F(w)+1$, and if $u,v$ are
adjacent they contribute equal degrees to each other. Conditioned on $F$,
Eq.~\eqref{eq:neighbors} involves disjoint independent edges for distinct
$j$. In any nonempty degree class, conditioning on all summands save one
bounds the probability of equality by $p^2+(1-p)^2\leq 5/9$. Multiplying
over the $\Omega(\sqrt{N})$ nonempty classes and taking a union bound over
all $\binom N2$ pairs proves that all vertex labels are distinct except with
probability $\exp(-\Omega(\sqrt{N}))$, uniquely recovering every
permutation.

For a uniformly random symmetric matrix over $\F_q$, turn each off-diagonal
entry into an edge if it lies in a fixed subset of $\lfloor q/2\rfloor$
field elements. This commutes with simultaneous row and column permutations
and induces the edge probability $p=\lfloor q/2\rfloor/q\in[1/3,1/2]$,
proving part~1 of Theorem~\ref{thm:own} (as well as the free-orbit bounds in
parts~1--2 of Theorem~\ref{thm:bell}). Note that while classical
random-graph asymmetry~\cite{ErdosRenyi} yields the sharper nonconstructive
free-orbit rate $f=1-\exp(-\Omega(N))$ for Theorem~\ref{thm:bell}(1)--(2),
the self-contained $\exp(-\Omega(\sqrt{N}))$ bound above additionally
supplies the self-certifying canonical labels required for
Theorem~\ref{thm:own}(1) and Remark~\ref{rem:filters}.

\subsection{Random codes over large fields}\label{sec:large}

When a linear code $C\subseteq\F_q^m$ has trivial \emph{hull}
$C\cap C^\perp=0$ (for the standard bilinear dot product over $\F_q$), its
orthogonal projector~\cite{Pendavingh,BOST}
\begin{equation}
 P_C=M^{\mathsf T}(MM^{\mathsf T})^{-1}M
 \label{eq:codeprojector}
\end{equation}
is independent of the generator basis $M$ and transforms as
$P_C\mapsto S_\pi P_C S_\pi^{\mathsf T}$ under~\eqref{eq:codeaction}.
Whenever all diagonal entries of $P_C$ are distinct, matching them uniquely
inverts every permutation in $O(m^3)$ field operations.

Consider $M=[I_n\mid B]$ with $B$ uniform over $\F_q^{n\times(m-n)}$.
Passing to the dual $[-B^{\mathsf T}\mid I_{m-n}]$ and swapping blocks if
needed, we may assume $n=k\leq m/2$. Set
\begin{equation}
 D=\det(MM^{\mathsf T}),\qquad
 A=M^{\mathsf T}\operatorname{adj}(MM^{\mathsf T})M.
\end{equation}
Both $D$ and each difference $A_{ii}-A_{jj}$ ($i\neq j$) have total degree
at most $2k$ in the entries of $B$. They are all nonzero formal polynomials
over every field: evaluating at $B=0$ gives $D=1$ and separates indices in
opposite blocks; for two indices in the left block, placing a single
indeterminate $t$ in the row of $B$ for the first index yields $D=1+t^2$ and
diagonal entries $1$ and $1+t^2$; for two indices in the right block,
placing $t$ in the first of those two columns yields diagonal entries $t^2$
and $0$ (including in characteristic two).

By the Schwartz--Zippel lemma~\cite{Schwartz,Zippel}, the probability that
$D$ or any $A_{ii}-A_{jj}$ vanishes is at most
\begin{equation}
 \min\left\{1,\frac{2k}{q}\left(1+\binom m2\right)\right\},
 \label{eq:failure}
\end{equation}
proving part~2 of Theorem~\ref{thm:own} (and completing
Eq.~\eqref{eq:code-free}). In particular, for $q=m^{\omega(1)}$---the regime
analyzed in Lemma~6.20 of~\cite{BNZ} for $m\geq 2n+1$---the failure
probability is negligible in $m$, independent of BNZ's own rigidity
estimate.

\subsection{Generalized Reed--Solomon matrices}\label{sec:grs}

Section~2.4.2 of~\cite{BNZ} also displays the parity-check matrix of a Goppa
code over an extension field as a starting matrix for column permutation
followed by row reduction (written $n\times t$ in their prose and displayed
as $t\times n$). Because this action depends only on the row space, the
matrix acts as a generator matrix for an $n$-dimensional generalized
Reed--Solomon code of length $m$ (writing $n$ and $m$ for BNZ's $t$ and
$n$): let $g$ be a polynomial of degree $n$ with nonzero leading
coefficient $g_n$, and let $\alpha_1,\dots,\alpha_m$ be distinct evaluation
points with $g(\alpha_j)\neq 0$. The row numerators in the displayed matrix
are evaluations of polynomials of degrees $0,\dots,n-1$ with common leading
coefficient $g_n$, and column $j$ carries denominator $g(\alpha_j)$. An
invertible triangular change of basis therefore brings the columns to the
generalized Reed--Solomon form
\begin{equation}
 v_j=w_j(1,\alpha_j,\dots,\alpha_j^{n-1})^{\mathsf T},
 \qquad w_j\neq 0.
\end{equation}
While Sidelnikov--Shestakov cryptanalysis~\cite{SS} recovers the secret
description, we give a direct permutation-recovery method that requires
neither the evaluation points nor the multipliers $w_j$.

For $2\leq n\leq m-2$, fix distinct positions $a,b,c,d$ and any ordered list
$J$ of $n-2$ other positions, and write $[a,c,J]$ for the determinant of the
corresponding columns. By the Vandermonde determinant,
\begin{equation}
 \frac{[a,c,J][b,d,J]}{[a,d,J][b,c,J]}
 =\frac{(\alpha_c-\alpha_a)(\alpha_d-\alpha_b)}
       {(\alpha_d-\alpha_a)(\alpha_c-\alpha_b)}.
 \label{eq:cross}
\end{equation}
The basis change, all multipliers $w_j$, and all factors involving $J$
cancel, leaving an injective fractional linear function of $\alpha_d$ for
fixed $a,b,c$. Enumerating the $<m^3$ possible images of three positions,
matching all remaining positions via~\eqref{eq:cross}, and checking each
candidate permutation by row reduction recovers the unique permutation on
any free orbit. For $n=1$, guessing the image of a nonzero entry fixes the
overall scalar and matches all entries (distinct by freeness); $n=m-1$
follows by duality. This proves part~4 of Theorem~\ref{thm:own}. Note that
this argument relies on row operations over the extension field itself;
restricting to a subfield subcode (as in a binary Goppa code) is a separate
operation and does not give a decryption attack on McEliece.

\subsection{Random codes over small fields and filtered domains}\label{sec:small-and-filters}

Over small fields such as $\F_2$, the diagonal of~\eqref{eq:codeprojector}
provides at most one bit per coordinate and the projector fails to exist
whenever $C\cap C^\perp\neq 0$ (asymptotically
$1-\prod_{j\geq 1}(1+2^{-j})^{-1}\approx 58\%$ of random binary
codes~\cite{SendHull}). In Theorem~1 of
our companion paper~\cite{Companion}, we give a deterministic
polynomial-time algorithm that canonically labels a uniformly random
$n$-dimensional code (or uniform systematic generator) over any finite field
when $k=\min(n,m-n)=\omega(\log m)$, failing with probability $o(1)$ over
varying fields and negligible probability in $m$ for every fixed field---and
down to the optimal combinatorial rigidity threshold
$k\geq(2+\delta)\log_q m$ with failure $o(1)$ for fixed $q$ (with empirical
$60/60$ labeling on classical irreducible binary Goppa codes up to $m=1024$
reported in Section~VII of~\cite{Companion}).
Combining that canonical labeling with Lemma~\ref{lem:orbit} proves part~3
of Theorem~\ref{thm:own}.

\begin{remark}[Defeating noticeable-fraction verifier filters]\label{rem:filters}
A natural attempt to block the tree in Fig.~\ref{fig:tree} or the code in
Section~\ref{sec:orbits} is to restrict the verifier to an efficiently
testable $G$-invariant subset $\mathcal Y\subseteq\mathcal X$---for example,
graphs with prescribed edge density, connectivity, or expansion, or linear
codes with trivial hull $C\cap C^\perp=0$ or large minimum distance.
However, the labeling algorithms in Sections~\ref{sec:random-graphs}
and~\ref{sec:large} and in~\cite{Companion} are \emph{self-certifying}:
distinct vertex labels, distinct projector diagonals, or a successful
canonical labeling certify that a sampled object $y$ lies on a free orbit
and provide $D_y$ on all of $\Orb_y$. Whenever $\mathcal Y$ has
inverse-polynomial measure $\mu(\mathcal Y)$ under the uniform distribution
and the labeling failure probability is $o(\mu(\mathcal Y))$---which holds
for every inverse-polynomial $\mu(\mathcal Y)$ for graphs and symmetric
matrices (failure $\exp(-\Omega(\sqrt{N}))$), for large-field codes with
$q=m^{\omega(1)}$ (combining Eqs.~\eqref{eq:sysfrac}
and~\eqref{eq:failure}), and for fixed-field codes with
$k=\omega(\log m)$~\cite{Companion}---an adversary simply samples
$O(\mu(\mathcal Y)^{-1}\log(1/\delta))$ uniform objects to find a certified
rigid $y\in\mathcal Y$, and then applies Lemma~\ref{lem:orbit} to prepare
any prescribed serial number inside $\mathcal Y$.
\end{remark}

\section{Discussion and conclusion}\label{sec:discussion}

Group actions enter quantum money in two fundamentally different ways.

\paragraph{Relation to invariant quantum money.}
In invariant-based proposals such as knot money~\cite{Knots,LMZ}
(see~\cite[Propositions~3.8--3.9 and Theorem~4.8]{SchmiedelYu} for a recent
general analysis of invariant schemes), a
serial number is a classical invariant constant on orbits, and security
relies on the hardness of preparing valid orbit superpositions. In Zhandry's
Abelian group-action construction~\cite{Abelian}, a single orbit suffices
and the serial number records Fourier phases on that orbit. The
symmetric-group instantiations of BNZ~\cite{BNZ} combine a non-Abelian
Fourier serial number with an ambient domain containing exponentially many
orbits. As Theorems~\ref{thm:bell}--\ref{thm:own} show, this combination
breaks all three concrete actions: even when the bank's starting object $x$
is secret, quantum lightning breaks via Bell pairs with no classical
algorithm, signed money breaks via an explicit rigid orbit, and same-orbit
or noticeable-fraction filters break via self-certifying random orbits.

\paragraph{What survives.}
Two natural directions remain within the group-action framework. The first
is an orbit-authenticated verifier built on a bank-chosen worst-case
starting object $x$ for which orbit membership is efficiently decidable
while isomorphism search remains hard---a separation that fails on random
instances of the problems above. The second is a genuinely \emph{transitive}
(single-orbit) free non-Abelian group action, which eliminates the choice of
orbit altogether. Even in the transitive case, however, two structural
constraints apply. First, as shown in Appendix~\ref{sec:assumptions}, the
trivial map $(gx,h)\mapsto h^{-1}(gx)$ solves preaction search on any free
orbit with probability equal to the commuting probability $\cprob(G)$ (at least
$1/r^2$ whenever $G$ contains an Abelian subgroup of index $r$, such as
dihedral groups where $\cprob(D_{2M})>1/4$), so $G$ cannot be close to Abelian.
Second, by Proposition~\ref{prop:bell}, an efficient clean preparation of
the uniform superposition over even a single free orbit of a group with real
characters already breaks quantum lightning. Identifying a concrete
non-Abelian group action that evades these obstructions while satisfying the
preaction assumptions of~\cite{BNZ} remains an open problem.

\appendix

\section{Failure of the intransitive preaction assumptions}\label{sec:assumptions}

Proposition~6.19 of~\cite{BNZ} proves that if an intransitive group action
is $\eps$-intransitive preaction secure (Definition~6.18 and
Assumptions~3--4 of~\cite{BNZ}) and has $\delta$-intractable bad irreps
(Assumption~5), then no quantum polynomial-time adversary produces two
registers passing verification with the same irreducible label with
probability exceeding $2\eps+\delta$. Theorems~\ref{thm:bell}
and~\ref{thm:main} therefore already imply that these hypotheses cannot
simultaneously hold for the three symmetric-group actions. Below we pinpoint
directly which assumptions fail and with what parameters.

\subsection{Preaction indistinguishability (Assumption~4)}

On a free orbit with fixed representative $x_i$, left action multiplies $g$
on the left, whereas a \emph{preaction} multiplies it on the right,
$gx_i\mapsto(gh^{-1})x_i$. Assumption~4 of~\cite{BNZ} asserts that one
quantum query to the challenge oracle
\begin{equation}
 gx_i\longmapsto (h_1 g h_2^{-b})x_i,\qquad b\in\{0,1\},
 \label{eq:challenge}
\end{equation}
for independent uniform $h_1,h_2\in G$, cannot distinguish $b=0$ from $b=1$
with nonnegligible guessing advantage over $1/2$. As in Lemma~6.15 and
Observation~6.16 of~\cite{BNZ}, left and right actions act on opposite
Fourier indices; Lemma~\ref{lem:orbit} enables fixing the right index on any
invertible free orbit.

\begin{proposition}\label{prop:pre}
Under the hypotheses of Lemma~\ref{lem:orbit}, suppose $\QFT_G$ and
$\QFT_G^\dagger$ are efficient and a valid basis index for an irreducible
representation $\rho_\lambda$ of dimension $d$ is available. For any unitary
challenge agreeing with Eq.~\eqref{eq:challenge} on the free orbit of $y$,
one query guesses a uniform bit $b\in\{0,1\}$ with probability
$1-\frac{1}{2d}$ in the ideal model (distinguishing gap $1-\frac{1}{d}$,
guessing advantage $\frac12(1-\frac{1}{d})$ over random guessing).
\end{proposition}

\begin{proof}
Prepare $\ket{\psi^{\lambda,y}_{ij}}$ for fixed $i,j$, query the challenge,
apply $V_y^\dagger$, and apply $\QFT_G$. Output $b=0$ if the first matrix
index remains $i$, and $b=1$ otherwise. By Eq.~\eqref{eq:action}, left
multiplication by $h_1$ preserves $i$ with probability~$1$. If $y=ax_i$,
right multiplication by $h_2^{-1}$ relative to $x_i$ acts as right
multiplication by $ah_2^{-1}a^{-1}$ relative to $y$ (again uniform in $G$),
transforming the first index $i$ by the conjugate representation
$\overline{\rho_\lambda}$. By Schur orthogonality~\eqref{eq:schur}, the
probability of measuring $i$ again when $b=1$ is $1/d$. Averaging over
$b\in\{0,1\}$ gives guessing probability
$\frac12\cdot 1+\frac12(1-\frac{1}{d})=1-\frac{1}{2d}$.
\end{proof}

For $S_N$ ($N\geq 2$), the explicit two-row partition
$\lambda=(\lceil N/2\rceil,\lfloor N/2\rfloor)$ has dimension
\begin{equation}
 d_\lambda
 =\frac{\lceil N/2\rceil-\lfloor N/2\rfloor+1}{\lceil N/2\rceil+1}
  \binom{N}{\lfloor N/2\rfloor}
 \geq\frac{2^N}{(N+1)^2}
 \label{eq:tworow}
\end{equation}
by the hook-length formula~\cite{Hook}, since
$\binom{N}{\lfloor N/2\rfloor}\geq 2^N/(N+1)$. Applying
Proposition~\ref{prop:pre} with this label on the free orbits of
Theorem~\ref{thm:main} achieves one-query guessing probability
$1-2^{-\Omega(N)}$ (advantage $\frac12-2^{-\Omega(N)}$ over $1/2$), refuting
the negligible-advantage requirement of Definition~6.18 of~\cite{BNZ} for
any unitary completion of~\eqref{eq:challenge} agreeing on $\Orb_y$. (On a
nonfree orbit $G/H$, the map $gH\mapsto gh^{-1}H$ is well defined only when
$h$ normalizes $H$; Proposition~\ref{prop:pre} requires agreement only on
$\Orb_y$, and Theorems~\ref{thm:bell}--\ref{thm:own} use no challenge
oracle.)

Entangling the multiplicity index $i$ with a reference register tightens the
$b=1$ false-positive rate further: preparing
$d_\lambda^{-1/2}\sum_{i=1}^{d_\lambda}\ket{i}\ket{\psi^{\lambda,y}_{ij}}$,
querying~\eqref{eq:challenge} on the second register, undoing $V_y$,
applying $\QFT_G$, and projecting the two $i$-registers onto the maximally
entangled state accepts with probability~$1$ when $b=0$ and
$|G|^{-1}\sum_{h_2}|d_\lambda^{-1}\chi_\lambda(h_2)|^2
=1/d_\lambda^2$ when $b=1$ by~\eqref{eq:schur}. Applying $\QFT_G$ to the first register of the full regular state
$|G|^{-1/2}\sum_g\ket{g^{-1}}\ket{gy}$, querying~\eqref{eq:challenge} and
applying $\QFT_G V_y^\dagger$ to the second register, measuring the common
label $\lambda$, projecting the two $i$-registers (the second matrix index
of the first register and the first matrix index of the second) onto the
maximally entangled state of dimension $d_\lambda$, and tracing out the
$j$-registers
averages over the Plancherel distribution and achieves distinguishing gap
$1-\sum_\lambda\frac{d_\lambda^2}{|G|}\frac{1}{d_\lambda^2}=1-\cprob(G)$,
where $\cprob(G)=|\widehat G|/|G|$ is the commuting probability of $G$.

\subsection{Preaction search (Assumption~3) and commuting probability}

Assumption~3 of~\cite{BNZ} asks to compute $(gh^{-1})x$ given $(gx,h)$ for
uniform $g,h\in G$. Because its prose fixes $x$ while its formal display
samples $x$ uniformly from $\mathcal X$, inverting one chosen orbit
(Theorem~\ref{thm:main}) does not by itself settle the distributional
statement; Theorem~\ref{thm:own}, however, breaks distributional
Assumption~3 directly on random graphs, random symmetric matrices,
large-field systematic codes, and (via~\cite{Companion}) random linear codes
with $k=\omega(\log m)$.

More generally, on \emph{any} free orbit of \emph{any} finite group $G$
(including transitive actions), the trivial algorithm returning
$h^{-1}(gx)=(h^{-1}g)x$ equals $(gh^{-1})x$ precisely when $gh=hg$, i.e.,
with probability $\cprob(G)$. Whenever $G$ contains an Abelian subgroup $H$ of
index $r=[G:H]$, we have $\cprob(G)\geq\pr[g,h\in H]=1/r^2$ (for dihedral
groups $D_{2M}$, $\cprob(D_{2M})>1/4$), ruling out negligible preaction-search
probability for any group of polynomially bounded Abelian index.

\subsection{Multiplicity-one irreducible representations (Assumption~5)}

Assumption~5 of~\cite{BNZ} requires that no efficient algorithm produce a
point $x\in\mathcal X$ and an irreducible representation of dimension
greater than~$1$ occurring with multiplicity~$1$ in $\C[\Orb_x]$. Let
$V=\{z\in\C^N:\sum_{i=1}^N z_i=0\}$ be the $(N-1)$-dimensional standard
representation of $S_N$, which is irreducible for $N\geq 3$. By Frobenius
reciprocity, the multiplicity of $V$ in $\C[G/H]$ is $\dim V^H$. If the
stabilizer $H$ has exactly two orbits on the $N$ coordinates, its fixed
vectors in $V$ are constant on each orbit subject to a single linear
relation, so $\dim V^H=1$.

All three BNZ domains admit immediate two-orbit witnesses whenever the
permutation degree is at least three (and $0<n<m$ for codes): the star graph
$K_{1,N-1}$ (stabilizer $S_{N-1}$), the diagonal matrix
$\diag(1,0,\dots,0)$ (stabilizer $S_{N-1}$), and the coordinate code
$[I_n\mid 0]$ (stabilizer $S_n\times S_{m-n}$). Each violates Assumption~5
with probability $\delta=1$. Restricting verification to free orbits or
excluding the standard representation removes these witnesses, while
Theorems~\ref{thm:bell} and~\ref{thm:main} continue to apply.


\begin{thebibliography}{99}

\bibitem{Wiesner}
S. Wiesner, \dref{10.1145/1008908.1008920}{Conjugate coding},
ACM SIGACT News \textbf{15}(1), 78--88 (1983).

\bibitem{Aaronson}
S. Aaronson, \dref{10.1109/CCC.2009.42}{Quantum copy-protection and
quantum money}, in \emph{Proc.\ CCC} (2009), pp.~229--242.

\bibitem{AC}
S. Aaronson and P. Christiano,
\dref{10.4086/toc.2013.v009a009}{Quantum money from hidden subspaces},
Theory Comput.\ \textbf{9}, 349--401 (2013).
Preliminary version in \emph{Proc.\ STOC} (2012).

\bibitem{Knots}
E. Farhi, D. Gosset, A. Hassidim, A. Lutomirski, and P. Shor,
\dref{10.1145/2090236.2090260}{Quantum money from knots},
in \emph{Proc.\ ITCS} (2012), pp.~276--289.
Preprint, \qref{1004.5127}{arXiv:1004.5127} (Section~3.4).

\bibitem{Lutomirski}
A. Lutomirski, S. Aaronson, E. Farhi, D. Gosset, A. Hassidim, J. Kelner,
and P. Shor,
\href{https://conference.iiis.tsinghua.edu.cn/ICS2010/content/paper/Paper_02.pdf}{Breaking
and making quantum money: Toward a new quantum cryptographic protocol},
in \emph{Proc.\ ICS} (2010), pp.~20--31.
Preprint, \qref{0912.3825}{arXiv:0912.3825}.

\bibitem{Lightning}
M. Zhandry, \dref{10.1007/978-3-030-17659-4_14}{Quantum lightning never
strikes the same state twice}, in \emph{EUROCRYPT 2019}, Part~III,
LNCS \textbf{11478} (Springer, 2019), pp.~408--438.
Full version, \qref{1711.02276}{arXiv:1711.02276}, Corollary~6.6.

\bibitem{Roberts}
B. Roberts,
\dref{10.1007/978-3-030-77886-6_19}{Security analysis of quantum lightning},
in \emph{EUROCRYPT 2021}, Part~II, LNCS \textbf{12697} (Springer, 2021),
pp.~562--567.

\bibitem{Abelian}
M. Zhandry, \dref{10.46298/theoretics.25.18}{Quantum money from Abelian
group actions}, TheoretiCS \textbf{4}, 18 (2025).
Preliminary version in \emph{Proc.\ ITCS} (2024).

\bibitem{BNZ}
J. Bostanci, B. Nehoran, and M. Zhandry,
\dref{10.1145/3717823.3718195}{A general quantum duality for
representations of groups with applications to quantum money, lightning,
and fire}, in \emph{Proc.\ STOC} (2025), pp.~201--212.
All section, lemma, remark, definition, assumption, and proposition numbers
refer to the full version, \qref{2411.00529v2}{arXiv:2411.00529v2}
(4 October 2025).

\bibitem{Companion}
A. Schmidhuber, \emph{Canonical labeling of random linear codes},
companion preprint (2026).

\bibitem{Beals}
R. Beals, \dref{10.1145/258533.258548}{Quantum computation of Fourier
transforms over symmetric groups}, in \emph{Proc.\ STOC} (1997),
pp.~48--53.

\bibitem{MRR}
C. Moore, D. Rockmore, and A. Russell,
\dref{10.1145/1198513.1198525}{Generic quantum Fourier transforms},
ACM Trans.\ Algorithms \textbf{2}, 707--723 (2006).

\bibitem{RRZ}
J. Rajakumar, D. Rathore, and L. Zhou,
\qref{2612.17325}{An efficient quantum Fourier transform over the
symmetric group}, arXiv:2612.17325 (2026), Theorem~1.1.

\bibitem{VK}
A. M. Vershik and S. V. Kerov,
\dref{10.1007/BF01086021}{Asymptotic of the largest and the typical
dimensions of irreducible representations of a symmetric group},
Funct.\ Anal.\ Appl.\ \textbf{19}, 21--31 (1985).

\bibitem{LWZ}
X. Li, Q. Wang, and Y. Zhou,
\qref{2607.23936}{The automorphism groups of random linear codes},
arXiv:2607.23936 (2026).

\bibitem{Hook}
J. S. Frame, G. de B. Robinson, and R. M. Thrall,
\dref{10.4153/CJM-1954-030-1}{The hook graphs of the symmetric group},
Canad.\ J. Math.\ \textbf{6}, 316--324 (1954).

\bibitem{KSS}
D. M. Kane, S. Sharif, and A. Silverberg,
\qref{2109.12643}{Quantum money from quaternion algebras},
Trans.\ Math.\ Cryptol.\ \textbf{2}(1), 60--83 (2022), Remark~3.2.

\bibitem{Kane}
D. M. Kane, \qref{1809.05925}{Quantum money from modular forms},
arXiv:1809.05925 (2018), Section~2.

\bibitem{LPR}
H. Lefmann, K. T. Phelps, and V. R\"odl,
\dref{10.1016/0097-3165(93)90028-7}{Rigid linear binary codes},
J. Combin.\ Theory Ser.\ A \textbf{63}, 110--128 (1993).

\bibitem{BK}
L. Babai and L. Ku\v{c}era, \dref{10.1109/SFCS.1979.8}{Canonical
labelling of graphs in linear average time}, in \emph{Proc.\ FOCS}
(1979), pp.~39--46.

\bibitem{BES}
L. Babai, P. Erd\H{o}s, and S. M. Selkow,
\dref{10.1137/0209047}{Random graph isomorphism},
SIAM J. Comput.\ \textbf{9}, 628--635 (1980).

\bibitem{ErdosRenyi}
P. Erd\H{o}s and A. R\'enyi,
\dref{10.1007/bf01895716}{Asymmetric graphs},
Acta Math.\ Acad.\ Sci.\ Hungar.\ \textbf{14}, 295--315 (1963).

\bibitem{Pendavingh}
R. A. Pendavingh, \dref{10.1007/s10801-013-0442-0}{On the evaluation at
$(-\iota,\iota)$ of the Tutte polynomial of a binary matroid},
J. Algebr.\ Comb.\ \textbf{39}, 141--152 (2014).

\bibitem{BOST}
M. Bardet, A. Otmani, and M. Saeed-Taha,
\dref{10.1109/ISIT.2019.8849855}{Permutation code equivalence is not
harder than graph isomorphism when hulls are trivial},
in \emph{Proc.\ IEEE ISIT} (2019), pp.~2464--2468.
Full version, \qref{1905.00073}{arXiv:1905.00073}.

\bibitem{Schwartz}
J. T. Schwartz, \dref{10.1145/322217.322225}{Fast probabilistic algorithms
for verification of polynomial identities}, J. ACM \textbf{27}, 701--717
(1980).

\bibitem{Zippel}
R. Zippel, \dref{10.1007/3-540-09519-5_73}{Probabilistic algorithms for
sparse polynomials}, in \emph{EUROSAM 1979}, LNCS \textbf{72}
(Springer, 1979), pp.~216--226.

\bibitem{SS}
V. M. Sidelnikov and S. O. Shestakov,
\dref{10.1515/dma.1992.2.4.439}{On insecurity of cryptosystems based on
generalized Reed--Solomon codes}, Discrete Math.\ Appl.\ \textbf{2},
439--444 (1992).

\bibitem{SendHull}
N. Sendrier,
\dref{10.1137/S0895480195294027}{On the dimension of the hull},
SIAM J. Discrete Math.\ \textbf{10}, 282--293 (1997).

\bibitem{LMZ}
J. Liu, H. Montgomery, and M. Zhandry,
\dref{10.1007/978-3-031-30545-0_21}{Another round of breaking and making
quantum money: How to not build it from lattices, and more},
in \emph{EUROCRYPT 2023}, Part~I, LNCS \textbf{14004}
(Springer, 2023), pp.~611--638.
Full version, \qref{2211.11994}{arXiv:2211.11994}.

\bibitem{SchmiedelYu}
H. Schmiedel and J. Yu,
\qref{2609.39774}{Anchoring the security of invariant quantum money},
arXiv:2609.39774 (2026), Propositions~3.8--3.9 and Theorem~4.8.

\end{thebibliography}
\end{document}